\documentclass[11pt]{amsart}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A negative answer to the complemented subspace problem for C[0,1]},pdfauthor={Ian D'Ambrosio}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\CI}{C[0,1]}
\newcommand{\W}{\mathcal W}
\newcommand{\Df}{D_{\mathrm f}}

\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\dist}{dist}
\title[Complemented subspaces of $\CI$]{A negative answer to the complemented subspace problem for $C[0,1]$}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\[3pt] {\normalfont\small Nth Research Collective}}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
We answer two questions recorded by Dodos, L\'opez-Abad and Todorcevic in 2010.
We construct a bounded projection on $C[0,1]$ whose range has separable dual and contains an infinite-dimensional reflexive subspace.
The range is not isomorphic to $C(K)$ for any compact Hausdorff space $K$.
The same projection answers Rosenthal's fixing problem negatively. It fixes the reflexive subspace pointwise but fixes no copy of $C[0,1]$.
The construction uses a Markov process on ordered trees. At every positive time a single countable set carries all transition probabilities.
The process preserves a reflexive space of functions up to scalar multiplication.
A difference of two time translates turns averages of the process into a projection.
\end{abstract}
\maketitle

\section{Two questions about the interval}

Dodos, L\'opez-Abad and Todorcevic record the complemented subspace problem as follows \cite[Section 7, Problem 9]{DLT}:
\begin{quote}
Is it true that every complemented subspace of $C[0,1]$ is isomorphic to a $C(K)$ space for some closed subset $K$ of $[0,1]$.
\end{quote}
We give a counterexample even if one allows arbitrary compact Hausdorff spaces.
All isomorphisms are Banach space isomorphisms. We identify $C(K)^*$ with the finite regular scalar measures on $K$.
For a countable $D\subset K$, we write $\ell_1(D)$ for the measures $\nu$ with $|\nu|(K\setminus D)=0$.
We say that $D$ carries these measures. Their closed supports need not be countable.

\begin{theorem}\label{main}
Over either the real or the complex field there is a bounded linear projection $P$ on $\CI$ with the following properties.
\begin{enumerate}
\item One countable set $D\subset[0,1]$ satisfies $P^*(\CI^*)\subseteq\ell_1(D)$.
\item The range $Z$ of $P$ contains a closed infinite-dimensional reflexive subspace with an unconditional basis.
\end{enumerate}
The dual of $Z$ is separable, and $Z$ is not isomorphic to any $C(K)$.
\end{theorem}

An operator \emph{fixes a copy} of a space if it is bounded below on a closed subspace isomorphic to that space.
In Rosenthal's fixing problem, a bounded operator $T$ on $\CI$ fixes a copy of an infinite-dimensional separable space containing no $c_0$.
The question is: ``Is it true that $T$ fixes a copy of $C[0,1]$?'' \cite[Section 7, Problem 10]{DLT}.
The projection of Theorem~\ref{main} fixes the reflexive subspace pointwise.
It cannot fix a copy of $\CI$, since every subspace of $Z$ has separable dual and $\CI$ does not.

\subsection{The idea}
Acuaviva used a semigroup with a thin carrier \cite[Lemma 4.1]{AL} and a projection built from averages \cite[Section 3]{AL} in the study of complemented subspaces of $L_1[0,1]$.
We use that strategy. Our problem is to obtain a \emph{countable} carrier while retaining an infinite-dimensional reflexive space of eigenfunctions.
We use uniform time averages at dyadic scales in place of resolvent averages.
Section~\ref{averages} shows exactly what the semigroup must supply.

To see the difficulty, give each of $n$ children of a vertex weight $1/n$.
Choose $m$ children uniformly and raise their weights to $1/m$. The expected weight of each child stays the same.
For example, one specified child among five survives a two-child sample with probability $2/5$. Its expected weight is $(2/5)(1/2)=1/5$.
Repeating this operation down a tree can remove infinite branches. But pure averages give only the supremum norm on the leaf coefficients.

We instead give the children total weight greater than one. This weight must grow without bound to give large sums of successive blocks.
Sampling now causes a loss in expectation. Each leaf sees the losses at \emph{all} its ancestors.
We label vertices so that the total loss stays below one on every path.
An extra erasure rate at each leaf then gives all coordinates the same decay.
The order of the labels also lets us join trees that almost attain the norms of separate blocks.

Sections~\ref{trees} and~\ref{process} construct the trees and the process. At positive times only finitely many leaves survive almost surely.
In Section~\ref{finish} this fact gives a shrinking basis, while the block estimate gives bounded completeness. Together they yield reflexivity.
The proof of Theorem~\ref{main} ends there.

\subsection{The positive operators}
The projection does not need to be positive. The process itself gives a second form of the fixing counterexample.

\begin{theorem}\label{dynamic}
On $\CI$ there is a strongly continuous semigroup $(P_t)_{t\ge0}$ of positive unital contractions with $P_0=I$.
There are a countable $D'\subset[0,1]$ and a closed infinite-dimensional reflexive subspace $X$ such that, for every $t>0$,
\[
 P_t^*(\CI^*)\subseteq\ell_1(D'),\qquad \ker(P_t-e^{-t}I)=X.
\]
This holds over either scalar field.
\end{theorem}

For $0<\eta<1$ take $0<t<-\log(1-\eta)$. Then $\|P_t\|=1$ and
\[
 (1-\eta)\|x\|<\|P_tx\|=e^{-t}\|x\|<\|x\|\qquad(0\ne x\in X).
\]
Here the operator varies and $X$ stays fixed. The restriction is a scalar multiple of the identity, not an isometry.
For the fixing problem with an isometry hypothesis, see Gasparis \cite{G}.
No $P_t$ for $t>0$ fixes a copy of $\CI$.
Indeed, if $T$ is bounded below on $V$, its adjoint range restricts onto $V^*$.
For $v^*\in V^*$ extend $Tv\mapsto v^*(v)$ by Hahn--Banach.
The adjoint ranges in Theorem~\ref{dynamic} are separable.
Sections~\ref{kernel} and~\ref{interval} identify the entire eigenspace and extend the process to the interval.

\subsection{Scope}
Plebanek and Salguero Alarc\'on \cite{PS} gave a counterexample for a nonseparable $C(K)$ space.
The ambient space here is the separable interval space.
Rosenthal's theorem for complemented subspaces with nonseparable dual gives a positive answer in that case \cite[Section 5]{R}.
There are also positive fixing results for subspaces of finite cotype \cite[Theorem 2]{Bo} and for asymptotic $\ell_1$ spaces \cite[Theorem 1.1]{Ga}.
For a different countability condition, see Hamad \cite[Proposition 2.2]{Ha}. He considers the points where the unit ball fails to be equicontinuous, not a set carrying measures.
For the related Banach lattice and unconditional basis problems see de Hevia, Mart\'inez-Cervantes, Salguero-Alarc\'on and Tradacete \cite{H} and Acuaviva \cite{AU}.
We give one counterexample, not a classification of complemented subspaces with separable dual.

\section{A projection from time averages}\label{averages}

Let $(A_s)_{s\ge0}$ be a strongly continuous contraction semigroup on a Banach space $B$, with $A_0=I$.
For $j\in\Z$ put
\[
 t_j=2^j,\qquad T_j x=\frac1{t_j}\int_0^{t_j}A_s x\dd s,
 \qquad H_j=\frac{I-A_{t_j}}2.
\]
The operators commute by the semigroup law. Splitting the doubled interval gives
\begin{equation}\label{split}
 T_j H_j=T_j-T_{j+1}.
\end{equation}
We put the two factors on opposite sides of a matrix product. Its square will then contain a telescoping sum.

\begin{proposition}\label{matrix}
On $\mathcal B=c_0(\Z,B)$, with supremum norm and decay at both ends, the matrix
\[
 Q_{jk}=\sqrt{t_j/t_k}\,T_jH_k
\]
defines a projection of norm at most $3+2\sqrt2$.
If $A_s=e^{-s}I$ on a closed subspace $E$ for all $s\ge0$, the range contains an isomorphic copy of $E$.
\end{proposition}
\begin{proof}
The integrals in $2t_j T_jH_k$ are over $[0,t_j]$ and $[t_k,t_k+t_j]$, with opposite signs.
Cancellation on their intersection gives
\begin{equation}\label{row}
 \|T_jH_k\|\le\min(1,t_k/t_j),\qquad \|Q_{jk}\|\le 2^{-|j-k|/2}.
\end{equation}
Each column tends to zero at both ends. The row bound sums to $3+2\sqrt2$.
Thus $Q$ maps finitely supported inputs into $\mathcal B$ and extends by density, with absolutely convergent rows.

Fix a column $l$, a row $j$ and $x\in B$. By \eqref{split},
\[
 \sum_{k=a}^b Q_{jk}Q_{kl}x
 =\sqrt{t_j/t_l}\,T_j(T_a-T_{b+1})H_l x.
\]
As $a\to-\infty$, $T_a$ tends strongly to $I$ by continuity at zero.
The other endpoint needs care: $T_{b+1}$ need not tend to zero, even strongly.
But \eqref{row} gives $\|T_{b+1}H_l\|\le t_l/t_{b+1}\to0$.
Truncating the output column in $\mathcal B$ now gives $(Q^2)_{jl}x=Q_{jl}x$. Density proves $Q^2=Q$.

Let $U_0x$ put $x$ at coordinate zero and zero elsewhere. For $x\in E$,
\begin{equation}\label{mode}
 (QU_0x)_0=\tfrac12(1-e^{-1})^2x.
\end{equation}
Thus $QU_0$ is bounded below on $E$.
\end{proof}

\begin{lemma}\label{transfer}
Suppose $B=C(\Omega)$ for a nonempty compact metric space with a clopen base.
Suppose one countable $\Df\subseteq\Omega$ carries $A_s^*\mu$ for every $\mu\in B^*$ and $s>0$.
Then $Q\mathcal B$ embeds isometrically in $\CI$ as the range of a bounded projection whose adjoint has a countable carrier.
\end{lemma}
\begin{proof}
Omit $[0,\epsilon]$ from the average defining $T_j$, keeping the denominator $t_j$, where $0<\epsilon<t_j$.
The resulting operator factors on the right through $A_\epsilon$ and differs from $T_j$ by at most $\epsilon/t_j$ in norm.
Since $\ell_1(\Df)$ is norm closed, $T_j^*B^*\subseteq\ell_1(\Df)$.
Commutativity puts $T_j$ on the right of $Q_{jk}$ as well.

The dual of $\mathcal B$ is $\ell_1(\Z,B^*)$. Indeed the sum of the norms of any finite set of coordinate restrictions is at most the functional norm.
Test on independently chosen almost norming vectors, adjusting their phases. Finite inputs are dense, so the restrictions determine the functional.
For a functional at one output coordinate, its image under $Q^*$ is a summable row by \eqref{row}, with each measure carried by $\Df$.
Approximation by finite sums gives
\[
 Q^*\mathcal B^*\subseteq\ell_1(\Z\times\Df).
\]

Enumerate $\Z$ by $n\ge1$. Place the corresponding copies of $\Omega$ in the disjoint intervals $[2^{-n},3\cdot2^{-n-1}]$.
For each embedding use twice the indicators of a countable separating clopen family as ternary digits, then rescale.
The maps are continuous injections of compact spaces. Denote the resulting points by $\iota(j,u)$.
The union of the copies with $0,1$ is closed, since only zero can be a limit from infinitely many copies.

For $h\in\mathcal B$ prescribe $h_j(u)$ at $\iota(j,u)$ and zero at $0,1$. Decay of the coordinate norms gives continuity at zero.
Interpolate affinely in every gap to get an isometry $J:\mathcal B\to\CI$.
Continuity follows because both endpoints approach the same limit along any convergent sequence of points in distinct gaps.
Define $(Lf)_j(u)=f(\iota(j,u))-f(0)$. Continuity at zero gives $Lf\in\mathcal B$, and $\|L\|\le2$, $LJ=I$.
Hence $P=JQL$ is a projection onto $JQ\mathcal B$.
Since $L^*\delta_{(j,u)}=\delta_{\iota(j,u)}-\delta_0$, the adjoint $L^*Q^*J^*$ has carrier
\[
 D=\{0\}\cup\iota(\Z\times\Df).\qedhere
\]
\end{proof}

\section{Ordered trees and large block sums}\label{trees}

We now construct the space on which the semigroup acts by $e^{-s}$.
Our trees define a norming family of functionals. A vertex combines its children by an average multiplied by a gain.
The gain grows slowly with the number of slots. Larger labels delay the growth, but every finite label eventually gives the same gain.

\subsection{Weights}
Let $\N=\{1,2,\ldots\}$ and let $\overline\N=\N\cup\{\infty\}$ be its one-point compactification.
Set $b_p=2^{-p-2}$ for $p\in\N$ and $b_\infty=0$.
For $p\in\overline\N$ and $n\ge1$ define
\[
 g_p(n)=\min(n^{b_p},1+\log n),\quad a_p(n)=g_p(n)/n.
\]
For $1\le m\le n$ we have
\begin{equation}\label{gain}
 1\le g_p(n)/g_p(m)\le(n/m)^{b_p}.
\end{equation}
Indeed $(1+r)e^{-b_p r}$ starts at one on $r\ge0$ and, for $b_p>0$, increases and then decreases.
Taking its minimum with one gives a nonincreasing function, also when $b_p=0$. Use $r=\log n$ to obtain the upper bound.
For $n\ge2$,
\begin{equation}\label{small}
 a_p(n)\le n^{-7/8}\le 2^{-7/8}<5/8.
\end{equation}

\subsection{Rules}
A tree is empty, a signed leaf $\pm e_i^*$ evaluating the $i$th coordinate with that sign, or an internal vertex with children.
Each internal vertex has a label $p\in\overline\N$ and $n\ge2$ ordered slots. Each holds a tree, possibly empty.
We identify a subtree without leaves with the empty tree. The support is the set of leaf indices.
We impose two rules at every vertex.
\begin{enumerate}
\item The nonempty children have successive supports. Every index in an earlier slot is smaller than every index in a later slot.
\item An internal child has label $r\ge p+1$, with $\infty+1=\infty$. Also $r$ exceeds every index in every earlier slot at this vertex.
\end{enumerate}
The second rule treats the first occupied slot differently from all later ones. This difference will allow us to join blocks.
Finite labels increase strictly along any path, so the sum of $b_p$ along a path is at most $1/4$.

Let $\W$ denote all such finite trees. The empty tree gives the zero functional. At a vertex with children $u_1,\ldots,u_n$ put
\[
 f_u=a_p(n)\sum_{j=1}^n f_{u_j}.
\]
Deleting leaves without renumbering slots and changing leaf signs preserve the rules.
We can also keep any $m\ge1$ slots in order, changing the arity to $m$. For $m=1$ substitute the retained child for the vertex.
Any promoted internal child has at least the old label, and no support grows. Thus the ancestor inequalities persist.

On real $c_{00}$ put $\|x\|=\sup_{u\in\W}|f_u(x)|$, and let $E$ be the completion.
This norm lies between the supremum and $\ell_1$ norms. Sign changes and coordinate deletions act contractively by the tree rules.
The coordinate vectors form a normalized unconditional basis: finite coordinate projections converge to the identity on finite vectors and hence by density.
Real multipliers bounded by one in modulus act contractively, since on each finite set they are convex combinations of sign choices.

\begin{lemma}\label{blocks}
Every sequence of successive normalized finite blocks of this basis has finite subsums of arbitrarily large norm.
\end{lemma}
\begin{proof}
We first pass to a subsequence and find $c>0$ with the following property.
For each fixed integer $d\ge1$, every sufficiently late block admits a tree of value at least $c$ supported on that block.
The tree is a leaf or has root label at least $d$. The threshold can depend on $d$, but $c$ cannot.

Choose for each block a tree of value greater than $7/8$. Remove leaves outside the block and arrange signs so all contributions are nonnegative.
If infinitely many trees are single leaves, use those. Otherwise discard them.
At the root, the first occupied child contributes at most $5/8$ by \eqref{small}, since its own evaluation is at most one.
The later children contribute more than $1/4$ together. Every later internal child has label exceeding an index of this block.

If the arities are bounded by $M$ on an infinite subsequence, one later child alone has value greater than $1/(4M)$ before weighting.
Use this child. It is a leaf or its label tends to infinity with the minimum block index.

Otherwise the arities $n$ tend to infinity. Empty the first occupied slot, keeping $n$ unchanged, and give the root label $d$.
All remaining internal children eventually have labels at least $d+1$. The inequalities involving earlier slots only lose constraints.
For this fixed finite $d$, eventually $g_d(n)=1+\log n\ge g_p(n)$ for every old root label $p$.
The remaining contribution therefore still exceeds $1/4$. This proves the property in all cases.

Given $m\ge2$, choose $m$ members of the subsequence successively. Start with $d=2$.
At each later choice take $d\ge2$ strictly larger than every index already used. Take a block sufficiently far out for this $d$.
The resulting trees fit under one root of label one and arity $m$. Its value on the subsum is at least $m a_1(m)c=cg_1(m)$.
This tends to infinity.
\end{proof}

\section{A process that leaves only finite trees}\label{process}

We need a compact state space where the transition operators preserve continuity.
The state records the path to each leaf, including unused slots along the way. It records nothing about a vertex with no leaves below it.

\subsection{The compact space}
The word of a present index $i$ records its sign and the triples $(n,j,p)$ along its path from the root.
Here $n$ is the arity, $j$ the slot taken, and $p$ the label. A singleton has just a sign.
For each sign and list of pairs $(n,j)$ of length $k$, take a separate compact component $\overline\N^k$ for the labels.
Let $L$ be the one-point compactification of the disjoint sum of these components. The extra point $\partial$ means absence.
Each component is clopen. Convergence to $\partial$ means eventual avoidance of every finite collection of components.

The space $L$ is countable, compact and metrizable with a clopen base. Indeed the compact components have countable clopen bases, and complements of finite unions of components form a base at $\partial$.
Let $\Df\subset L^\N$ be the codes of finite trees, with $\partial$ at absent indices. Let $\Omega$ be their closure and $o$ the empty code.
Then $\Omega$ is compact metric with a clopen base.

For $u\in\Omega$ let $I(u)=\{i:u_i\ne\partial\}$. Any finite list of its present words, with all other indices absent, gives an admissible finite tree.
Indeed, approximate $u$ by finite codes and delete the other leaves. The signs, arities and slots on that list eventually agree with the limiting ones.
Thus the common path prefixes and the order of the leaves agree. Equalities of shared labels pass to the limit.
So do the label inequalities, since successor is continuous on $\overline\N$ and the order relation is closed.
In particular $\Df=\{u:|I(u)|<\infty\}$ is countable.

Let $F_i(u)$ be zero at absence and otherwise the sign times the product of $a_p(n)$ along the word.
This is continuous within each component, including at infinite labels.
By \eqref{small}, a product bounded away from zero bounds both the depth and all arities. Only finitely many components then occur.
This proves continuity at absence. Conversely, on each present component $|F_i|$ is at least the product of the reciprocals of the arities.
On finite codes $\sum x_i F_i(u)=f_u(x)$ for finite $x$. Density identifies $E$ isometrically with the closed real span of the $F_i$ in $C(\Omega)$.

\subsection{Pruning and compensation}
For $n\ge2$ set $m=\lfloor n/2\rfloor$ and
\[
 d_p(n)=1-g_p(m)/g_p(n).
\]
Since $n/m\le3$, \eqref{gain} gives $0\le d_p(n)\le 1-3^{-b_p}\le b_p\log 3$.
Thus the sum of these losses on any path is at most $(\log 3)/4<1$.

Start on a finite tree. Give each internal vertex an independent rate-one Poisson clock.
At a ring retain a uniformly chosen $m$-subset of its current $n$ slots, in order. Contract the vertex when $m=1$.
At each present leaf erase it at the current rate
\begin{equation}\label{kill}
 \kappa_i=1-\sum_{(n,j,p)\text{ in its word}} d_p(n).
\end{equation}
Use independent rate-one proposals at the leaves with independent uniform marks on $[0,1]$. Accept a proposal if the mark is at most $\kappa_i$.
Use independent randomness for the slot samples. Preassign all clocks and marks to the original vertices and leaves, ignoring them after removal.
Every jump decreases the number of leaves plus the sum of the arities. Each finite tree has only finitely many possible successors.

An erased leaf leaves an empty slot. Until pruning, this slot still counts in the arity whenever the vertex remains.
For example, a binary vertex with one occupied slot keeps its only child with probability $1/2$ at the first ring, not one.
Consequently restriction to any list of leaf indices commutes with evolution on finite trees.
Use the same proposals and samples on the shared paths. Other leaves affect neither their slot numbers nor their erasure rates.
Once the last observed descendant disappears, the corresponding vertex has no further effect on the restriction.

Write $A_t h(u)$ for the expectation of $h$ at time $t$ from a finite tree $u$.
At an ancestor ring the expected multiplier of $F_i$ is
\[
 \frac mn\frac{a_p(m)}{a_p(n)}=\frac{g_p(m)}{g_p(n)}=1-d_p(n).
\]
Here $a_p(1)=1$ accounts for contraction. The same formula holds for $|F_i|$ because signs do not change.
Rings off the path have no effect. Adding the leaf loss in \eqref{kill} gives total infinitesimal loss one, and absent coordinates stay zero.
In detail, the probability of two or more proposals in an interval of length $r$ is $O(r^2)$ uniformly over successors of the initial finite tree.
Conditioning at time $t$ gives the differential equation $\frac{d}{dt} A_t f=-A_t f$ for each of these two functions. Hence
\begin{equation}\label{eigen}
 A_tF_i=e^{-t}F_i,\qquad A_t|F_i|=e^{-t}|F_i|.
\end{equation}

\begin{lemma}\label{feller}
The operators extend to a strongly continuous semigroup of positive unital contractions on $C(\Omega)$.
For every starting code, the marginal on any finite list of indices is the law of the finite chain on that restriction.
\end{lemma}
\begin{proof}
For a continuous function of finitely many words, define its expectation at any input by running the chain on the finite restriction.
This is well defined by consistency: compare two lists on their union.
To prove continuity let the inputs $u^q$ tend to $u$. First consider the tested indices present in $u$.
Their restrictions eventually have fixed shapes and signs. Couple the proposals and samples on these shapes. All labels converge.
Almost surely only finitely many proposals occur before $t$. At each leaf proposal the fresh mark differs almost surely from its limiting threshold.
For each current shape the threshold is continuous in the labels. Induction over proposals gives eventual agreement of choices and convergence of output words on this list.

For an index absent in $u$, even the shape in $u^q$ need not stabilize.
Let $K$ be any nonempty finite union of present word components. On $K$ the absolute path product has a positive lower bound $c_K$.
By \eqref{eigen}, the probability of an output word in $K$ is at most
\[
 c_K^{-1} e^{-t}|F_i(u^q)|\longrightarrow0.
\]
Thus each such output tends to $\partial$ in probability. Together with convergence for the present list, this proves convergence of joint expectations.
Indeed one can first replace these last outputs by $\partial$ with error tending to zero by uniform continuity.

The continuous functions of finitely many words are dense: a finite cover by clopen cylinders of small oscillation refines to a finite disjoint partition.
The expectations therefore extend by contractivity. Positivity and preservation of constants persist. The semigroup law holds on finite inputs, whose successors are finite, hence on all inputs by continuity.
The Riesz representation theorem gives probability measures $A_t^*\delta_u$.
Continuous tests on finite products determine their marginals, proving the assertion about restrictions.

It remains to check uniform convergence at zero. Use clopen cylinder tests formed from finitely many clopen subsets of present components and their complements.
These generate a base by the topology at $\partial$, so their linear span is dense, allowing finite intersections.
Let $b$ bound the tested depths. A word of depth at most $b$ cannot change without an ancestor or leaf proposal.
A deeper word cannot enter a tested component unless at least one of its first $b+1$ vertices receives a proposal.
For a surviving leaf, every unmarked ancestor stays on its path. Absence persists.
The probability of a changed test on $r$ coordinates is at most $r(b+1)(1-e^{-t})$, uniformly in the input.
Density and contractivity give strong continuity at zero, hence at every time.
\end{proof}

\begin{lemma}\label{carrier}
For every $t>0$, $A_t^*C(\Omega)^*\subseteq\ell_1(\Df)$.
\end{lemma}
\begin{proof}
Fix a starting code $u$. Almost surely no absent index appears, by the finite marginals and countability.
Suppose $I(u)$ is infinite. The consistent finite paths determine a unique branch with infinitely many descendant indices at every level.
Indeed each vertex has finite arity. Every occupied slot preceding another has only finitely many indices, since they lie below any fixed index in the later slot.
Thus exactly one slot has infinitely many descendants. After any finite number of steps only finitely many indices lie outside the chosen subtree.

Take any finite nonempty sample of leaves below the first $k$ chosen slots. Run the chain on this restriction.
For even one sampled leaf to survive, each of the first $k$ vertices must pass the following test.
Either its clock does not ring by $t$, or its first sample retains the chosen slot.
Indeed an ancestor of a surviving leaf cannot disappear before its own first ring. Empty slots still count, so the first sample uses the original arity.
These tests concern independent preassigned clocks and first samples. The probability that any sampled leaf survives is therefore at most
\[
 \left(e^{-t}+\tfrac12(1-e^{-t})\right)^k.
\]
The crucial point is that the bound does not depend on the size of the sample. All these leaves share the same ancestor tests.
Exhaust the descendant indices by finite samples, using Lemma~\ref{feller} for each. The same bound holds for survival of any descendant.
Infinitely many surviving leaves require such survival at every depth. Letting $k\to\infty$ proves the assertion for point masses.

For $v\in\Df$, the function $u\mapsto(A_t^*\delta_u)(\{v\})$ is Borel by decreasing continuous approximations to the singleton indicator.
These nonnegative functions sum to one. Integrate them against any finite scalar measure $\mu$.
The resulting coefficients have sum of absolute values at most $\|\mu\|$, by domination with $|\mu|$.
Testing against continuous functions and integrating the absolutely dominated series identifies the atomic measure with $A_t^*\mu$.
\end{proof}

\section{Reflexivity and the complemented subspace}\label{finish}

\begin{proposition}\label{reflex}
The basis of $E$ is shrinking and boundedly complete. In particular $E$ is reflexive.
\end{proposition}
\begin{proof}
Let $e_i^*$ now denote the coordinate functionals on $E$. To prove that their span is dense in $E^*$, extend any $\lambda\in E^*$ to $\tilde\lambda\in C(\Omega)^*$ by Hahn--Banach.
The identity $A_1|_E=e^{-1}I$ follows from \eqref{eigen} and density. Thus
\[
 \lambda=(e A_1^*\tilde\lambda)|_E.
\]
By Lemma~\ref{carrier}, the functional before restriction is a norm limit of finite sums of evaluations on finite trees.
Each evaluation restricts to a finite linear combination of the $e_i^*$. This proves shrinking.

Suppose $s_n=\sum_{i\le n}\alpha_i e_i$ have norms at most $M$ but are not Cauchy.
Choose successive disjoint intervals $(a_j,b_j]$ such that $v_j=s_{b_j}-s_{a_j}$ have norms bounded below by some $\delta>0$.
Every finite subsum of the normalized blocks $v_j/\|v_j\|$ is a coordinate multiplier of a sufficiently late $s_n$, with multipliers bounded by $1/\delta$.
Its norm is at most $M/\delta$, contradicting Lemma~\ref{blocks}. Thus bounded partial sums always give convergence.

For $z\in E^{**}$ set $\alpha_i=z(e_i^*)$. If $S_n$ is the partial sum projection, then $\lambda(s_n)=z(S_n^*\lambda)$ for $\lambda\in E^*$.
Contractivity gives $\|s_n\|\le\|z\|$. The limit represents $z$ on every coordinate functional, hence on all of $E^*$ by shrinking.
\end{proof}

For complex scalars let $E$ denote the closed complex span of the same coordinates $F_i$ in complex $C(\Omega)$.
The real and imaginary parts lie in the real space just studied. Conversely every such pair determines an element of the complex span after closure.
The complex norm lies between the maximum and the sum of their norms. Thus bounded completeness passes to the complex space by taking the two parts separately.
The tree formula still gives contractive coordinate deletions, so the basis remains unconditional.
The shrinking and bidual arguments apply with complex functionals. We use the same probability kernels on complex functions throughout.

\begin{lemma}\label{countable}
The space $E$ does not embed isomorphically in $C(K)$ if $K$ is countable and compact Hausdorff.
\end{lemma}
\begin{proof}
Suppose $U:E\to C(K)$ is an isomorphic embedding. Since $E$ is infinite dimensional, we can enumerate $K$ as $s_1,s_2,\ldots$.
We construct a vector whose image has norm one but misses that norm at every point.

Set $x_0=0$. At step $n$ choose a nonzero vector $w_n$ on the next $n+1$ basis positions after all earlier supports such that
\[
 (Uw_n)(s_i)=0\qquad(1\le i\le n).
\]
There are only $n$ linear conditions. Choose $r_n>0$ so that
\[
 x_n=x_{n-1}+r_n w_n,\qquad \|Ux_n\|=1-2^{-n}.
\]
The norm starts below this value and tends to infinity with $r_n$ since $Uw_n\ne0$.
The lower bound for $U$ keeps the $x_n$ bounded. Each intermediate partial sum in basis order is a contractive truncation of some $x_n$.
Bounded completeness gives a limit $x\in E$. Now $\|Ux\|=1$, but
\[
 |(Ux)(s_i)|=|(Ux_{i-1})(s_i)|<1\qquad(i\ge1).
\]
This contradicts norm attainment on a compact space.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Proposition~\ref{matrix} and Lemma~\ref{transfer} to the semigroup of Lemma~\ref{feller} with the carrier of Lemma~\ref{carrier}.
The resulting $P=JQL$ has norm at most $6+4\sqrt2$.
The map $JQU_0$ embeds $E$ into $Z=P\CI$ by \eqref{mode}. Its image is closed and has the transported unconditional basis.
It is reflexive by Proposition~\ref{reflex}, since an isomorphism intertwines the canonical embeddings into the biduals.

For $\mu\in Z^*$ the functional $\mu P$ belongs to the adjoint range since $(\mu P)P=\mu P$. Its restriction to $Z$ is $\mu$.
Thus $Z^*$ is a continuous image of a subspace of the separable space $\ell_1(D)$, and is separable.
If $Z\simeq C(K)$, then $K$ is countable. Indeed distinct point masses in $C(K)^*$ are at distance two, since continuous functions separate disjoint closed sets in compact Hausdorff spaces.
This contradicts Lemma~\ref{countable}.
\end{proof}

This also proves the assertion about fixing. A reflexive space contains no copy of $c_0$.
Indeed a closed subspace of a reflexive space is reflexive: compose a bidual element with restriction to the subspace, and represent the composition by an ambient vector.
Hahn--Banach separation puts that vector in the subspace, and surjectivity of restriction gives the representation there.
But $c_0^*=\ell_1$ by the scalar case of the dual calculation in Lemma~\ref{transfer}. Summation on $\ell_1$ is not represented by a null sequence.
Finally, a copy of $\CI$ on which $P$ is bounded below would give a closed isomorphic copy in $Z$.
Its dual is nonseparable by the interval point masses, contrary to Hahn--Banach restriction from $Z^*$.

\subsection{Two questions of Rosenthal}
For a complemented subspace $X$ of a separable $C(K)$ containing an infinite-dimensional reflexive subspace, Rosenthal asks: ``Is $X$ isomorphic to $C([0,1])$?'' \cite[Section 5, Problem 1]{R}.
For $X$ isomorphic to a complemented subspace of a separable $C(K)$, with $X^*$ separable, he asks in Problem 2:
``Does $X$ embed in $C(\alpha+)$ for some countable ordinal $\alpha$? What if $Sz(X)=\omega^2$?''
Our $Z$ answers the first problem and the unrestricted part of the second negatively.
Indeed the ordinal interval $[0,\alpha]$ is countable and compact for countable $\alpha$, so Lemma~\ref{countable} applies.
We do not settle the additional question about the Szlenk index.

\begin{corollary}
The real range $Z$ is not isomorphic to any Banach lattice.
\end{corollary}
\begin{proof}
The space $Z$ is separable as a subspace of $\CI$, and $P$ complements it in that real $C(K)$ space.
If $Z$ were isomorphic to a Banach lattice, \cite[Corollary 2.4]{H} would give an isomorphism to some $C(L)$.
That implication does not require a positive or contractive projection. See also the discussion after Theorem 5.17 in \cite[Section 5]{R}.
Theorem~\ref{main} excludes this conclusion.
\end{proof}

The point here is that the ambient lattice is $\CI$. Acuaviva \cite{AU} already gives a counterexample for separable Banach lattices.

\section{The whole eigenspace on the code space}\label{kernel}

The signed coordinates are not the only eigenfunctions. A leaf keeps its sign until it disappears, so its two signs can carry independent values.
Put $F_i^+=(|F_i|+F_i)/2$ and $F_i^-=(|F_i|-F_i)/2$. Let $Y$ be the closed span of all these functions.

\begin{proposition}\label{whole}
For each $t>0$, $\ker(A_t-e^{-t}I)=Y$, and $Y\simeq E\oplus E$.
\end{proposition}
\begin{proof}
Start over the reals. Both parts satisfy \eqref{eigen}. For finite vectors $b,c$ write $W(b,c)=\sum_i(b_iF_i^++c_iF_i^-)$. Then
\begin{equation}\label{double}
 \tfrac12\max(\|b\|,\|c\|)\le \|W(b,c)\|\le\|b\|+\|c\|.
\end{equation}
For the upper bound evaluate on finite trees. Delete the negative leaves to test $b$. Delete the positive leaves and reverse signs to test $c$.
For the lower bound take a tree nearly attaining the norm of $b$, arranging all contributions to be nonnegative.
The indices with $b_i\ge0$ or those with $b_i<0$ account for at least half its value.
Keep such a group and give all its leaves positive signs. This removes the $c$ term, and the absolute value gives the retained contribution.
For $c$ use negative leaves. This proves \eqref{double}, so completion gives the asserted isomorphism.

Fix one $t>0$ and suppose $A_t h=e^{-t}h$. Then $h(o)=0$. Let $b_i,c_i$ be its values on the positive and negative single leaves of index $i$.
On every finite tree $u$ we claim
\begin{equation}\label{finite}
 h(u)=\sum_{i\in I(u)}(b_i F_i^+(u)+c_i F_i^-(u)).
\end{equation}
The formula holds for the empty tree and singletons. Induct on the number of leaves plus the sum of all arities.
Each jump decreases this integer. At any tree with an internal vertex, the total exit rate $r$ exceeds one.
There is at least one internal clock and at least one leaf of strictly positive erasure rate.
The probability of being at $u$ at time $t$ is $e^{-rt}$, since no return is possible.
With the original set $I(u)$ fixed, the sum in \eqref{finite} defines an eigenfunction agreeing with $h$ at every strict successor by induction.
Their difference at $u$ is therefore annihilated by $e^{-t}-e^{-rt}\ne0$.

On finite trees, $W(b_{\le N},c_{\le N})$ equals $h$ after deleting indices above $N$, by \eqref{finite}.
Its norm is at most $\|h\|$ by density. By \eqref{double}, both sequences of partial sums in $E$ are bounded.
Bounded completeness gives $b,c\in E$, and \eqref{finite} gives $h=W(b,c)$ on a dense set, hence everywhere.
For complex functions apply the argument separately to the real and imaginary parts.
The real isomorphism $W$ extends to the complex sums since the maximum and sum of the two part norms bound the complex norm.
\end{proof}

\section{A strongly continuous process on the interval}\label{interval}

Embed $\Omega$ as a closed subset $F$ of $[0,1]$ using the clopen digits of Lemma~\ref{transfer}.
Rescale the two extreme points to $0,1$ and use the same notation for $o,\Df$ in $F$.
Let $B:C(F)\to\CI$ be affine interpolation over the gaps, an isometry.
The formula $BA_t(h|_F)$ alone cannot work. It kills every function supported in a gap, even as $t$ decreases to zero.
Instead we introduce countably many additional starting points. They retain the initial values for short times.

Bisect all gaps repeatedly. Enumerate the inserted midpoints $y_k$, starting at one, so their parent endpoints $l_k,r_k$ belong to $F$ or occur earlier.
For example, number the gaps and order by gap number plus bisection depth, breaking finite ties arbitrarily.
Write $F_0=F$, $F_m=F\cup\{y_1,\ldots,y_m\}$ and $F_*=\bigcup_m F_m$.
The set $F_*$ is dense. At insertion, $(l_k,r_k)$ is a gap of $F_{k-1}$.

On $F$ put $P_t h=A_t(h|_F)$. At $y_k$ put $\lambda=2^k$, $a=1+\lambda$ and write
\[
 u(t)=\tfrac12\big(P_t h(l_k)+P_t h(r_k)\big),\qquad v(t)=P_t h(y_k).
\]
Define the latter recursively by
\begin{equation}\label{jump}
 v(t)=e^{-at}h(y_k)+\int_0^t e^{-as}\big[\lambda u(t-s)+h(o)\big]\dd s.
\end{equation}
This means waiting an exponential time of rate $a$, then jumping at rates $\lambda/2$ to each endpoint and one to $o$.
Later midpoint indices strictly decrease. On reaching $F$ use its given transitions.
The weights in \eqref{jump} are nonnegative and sum to one, so the prescription preserves constants and is positive and contractive.
It uses only data in $F_k$ from starts in $F_k$.

For the semigroup identity at $y_k$, split the integral for time $s+t$ at $s$.
The tail and the initial exponential term combine to $e^{-as}P_t h(y_k)$.
In the integral up to $s$, induction on $k$ gives the endpoint values at time $s-r$ for data $P_t h$, where $r$ is the integration variable.
The value at $o$ stays fixed. Thus the formula is precisely $P_s(P_t h)(y_k)$.
This argument holds on each $F_k$ before extending to the interval.

\begin{lemma}\label{extend}
The prescription on $F_*$ extends to a strongly continuous semigroup of positive unital contractions on $\CI$.
\end{lemma}
\begin{proof}
First take $h$ affine on all gaps of some $F_N$ with $t\mapsto A_t(h|_F)$ Lipschitz in norm on $[0,\infty)$.
Such data are dense. Indeed, a finite $\epsilon$-net from $F_*$ eventually lies in $F_N$, so the largest gap length tends to zero.
Interpolation on $F_N$ therefore approximates any continuous input uniformly.
Replace its restriction $f$ on $F$ by $\delta^{-1}\int_0^\delta A_r f\dd r$.
Keep the first $N$ added values and interpolate again. The change is bounded by $\sup_{r\le\delta}\|A_r f-f\|$, which tends to zero.
Translating the integration interval gives a Lipschitz constant $2\|f\|/\delta$ for the new orbit on $F$.

Substitute $r=t-s$ in \eqref{jump}. Continuity of the endpoint orbits and differentiation of the resulting integral give
\begin{equation}\label{ode}
 v'=\lambda u+h(o)-av,\qquad v(0)=h(y_k).
\end{equation}
At each of the first $N$ points, $|v'|\le 2a\|h\|$ by contractivity.
Choose $L$ at least as large as these finitely many bounds, the orbit constant on $F$, and $2\|h\|$.

We claim that this same constant works at all later points despite the unbounded rates.
Suppose it works up to stage $k-1$ for $k>N$. Then $u$ is $L$-Lipschitz.
The midpoint and endpoints lie in the closure of a single gap of $F_N$. Thus $v(0)=u(0)$ by affinity.
The large terms in \eqref{ode} cancel at zero, giving $|v'(0)|=|h(o)-h(y_k)|\le L$.
For $d>0$, subtract \eqref{ode} from its translate by $d$ and solve the difference equation. This gives
\[
 \frac{|v(t+d)-v(t)|}{d}
 \le e^{-at}\frac{|v(d)-v(0)|}{d}
       +\frac{\lambda L}{a}(1-e^{-at}).
\]
Let $d\downarrow0$. Since $\lambda/a<1$, we obtain $|v'(t)|\le L$. This completes the induction without differentiating $u$.

Equation~\eqref{ode} now gives
\[
 |v(t)-u(t)|\le (L+2\|h\|)2^{-k}\qquad(k>N).
\]
At each time interpolate the data on $F_m$. These data are continuous on $F$ and the added points are isolated in $F_m$.
The change at step $k$ is piecewise affine in $[l_k,r_k]$, zero at both endpoints and $v(t)-u(t)$ at the midpoint. It vanishes elsewhere.
Thus the changes are summable in supremum norm uniformly in time. The interpolants have the same time Lipschitz bound $L$.
Their limit gives a continuous extension at each time with initial value $h$ and the same bound.

Approximate arbitrary $h$ by these data. Contractivity on $F_*$ and density give convergence in supremum norm uniformly in time.
This proves strong continuity. Positivity, preservation of constants and the semigroup law pass from $F_*$ to the interval by continuity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dynamic}]
Set $X=BY$. Proposition~\ref{whole} gives $X\simeq E\oplus E$, so it is infinite dimensional and reflexive.
For $x\in X$, $x(o)=0$ and each initial midpoint value is the average of its endpoint values.
Starting on $F$, induction in \eqref{ode} gives $P_t x=e^{-t}x$ on $F_*$, hence everywhere.

Conversely fix $t>0$ and let $P_t h=e^{-t}h$. Its restriction to $F$ lies in $Y$.
Subtract $B(h|_F)$ to obtain an eigenfunction vanishing on $F$.
If it vanishes on $F_{k-1}$, all its images under $P_s$ vanish there by invariance of that stage.
Thus \eqref{jump} multiplies its value at $y_k$ by $e^{-at}\ne e^{-t}$, so this value is zero.
Induction and density prove $h=B(h|_F)$. We have used the eigen-equation at only one time.

For the carrier, first start in $F_*$. The expected time to enter $F_m$ is at most
\[
 \sum_{k>m}(1+2^k)^{-1}\le 2^{-m}.
\]
Indeed each midpoint occurs at most once, and conditional on a visit its mean waiting time is the indicated reciprocal. After entry there is no exit.
Thus at time $s>0$ the mass of $F_m$ is at least $1-2^{-m}/s$.
For each integer $n\ge1$, the function $\max(0,1-n\dist(\cdot,F_m))$ dominates the indicator of $F_m$.
Its image under $P_s$ has the same lower bound on $F_*$, hence everywhere by continuity.
Let $n\to\infty$ and use bounded convergence for each starting law. The bound therefore holds for all starts.
Letting $m\to\infty$ gives full mass on $F_*$, which need not be countable.

Now put $D'=\Df\cup\{y_k:k\ge1\}$. From $F$, every positive-time law is carried by $D'$ by Lemma~\ref{carrier}.
From a midpoint the holding atom belongs to $D'$. The jump part in \eqref{jump} is carried by $D'$ by induction, since the remaining time is positive except at one integration endpoint.
For these mixtures each atom probability is Borel in start and time. Approximate the singleton indicator by decreasing continuous functions as above.
Their expectations are jointly continuous by strong continuity and continuity in the start.
Thus one can integrate the countably many atom probabilities, whose sum is one, and identify the mixture by continuous tests.

Apply the semigroup law at two successive times $t/2$. The first law lives on $F_*$ for any start. From each such point the second law lives on $D'$.
Thus $D'$ carries every law at time $t>0$. Integrating the atom probabilities as in Lemma~\ref{carrier} gives the assertion for arbitrary initial measures.
\end{proof}

\section*{Acknowledgments}
Beyond, a research system operated by Nth Research Collective, gave material assistance with the construction, the development and checking of the proofs, and the text.
The author accepts full responsibility for all mathematical claims and proofs. This preprint has not been peer reviewed.

\end{document}